\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage{tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Projective inscribability of polytopes with few facets}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\aff}{aff}
\title{Projective inscribability of polytopes with few facets}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 2, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24759708}\\
\small \href{https://github.com/6/clank-lab/tree/few-facet-inscribability-v1/results/few-facet-inscribability/lean}{Lean development}}
\begin{document}
\maketitle
\begin{abstract}
We prove Branko Grünbaum's 1967 conjecture that every combinatorial type of $d$-polytope with at most $d+3$ facets has a representative with all its vertices on a sphere. In fact, a projective transformation preserving the face incidences takes every realization of such a type to an inscribed polytope. Dually, every realization with at most $d+3$ vertices can be carried to one whose facets all touch an interior ball. An earlier unreviewed post by himbodhisattva claims this for one realization of each cyclic polytope with $d+3$ vertices, the case left open by Doolittle, Labbé, Lange, Sinn, Spreer and Ziegler. We build on its distance-matrix construction. In the main case we represent points of the polytope by pairs of probability distributions on a line with the same mean. Distances between their positions give a quadratic function that vanishes at the vertices. A correction for coincident positions makes its zero set an ellipsoid through those vertices. Lean checks the one-dimensional distance identity and its bound on the quadratic form. Exact rational computations check examples of the written geometric proof.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}
\medskip
\noindent\small 2020 Mathematics Subject Classification: 52B11, 52B35.\\
Keywords: inscribed polytope, projective equivalence, Gale transform.\normalsize

\section{Introduction}
Branko Grünbaum closed \S13.5 of \emph{Convex Polytopes} (1967, p.~288) with the following conjecture \cite{grunbaum}.
\begin{quote}
It may be conjectured that every type of $d$-polytope with at most $d+3$ facets has representatives which are inscribable in a $(d-1)$-sphere.
\end{quote}
An inscribed polytope has every vertex on the sphere. A circumscribed polytope contains the ball and every facet is tangent to it. Write a projective map in affine coordinates as $x\mapsto (Mx+c)/(w\cdot x+\delta)$. It is \emph{admissible} on a polytope if its homogeneous matrix can be scaled so that $w\cdot x+\delta>0$ throughout the polytope.
\begin{theorem}\label{thm:main}
Let $P$ be a bounded, full-dimensional real $d$-polytope, $d\ge1$. If $P$ has at most $d+3$ facets, an admissible projective transformation takes $P$ to an inscribed polytope. Dually, if $P$ has at most $d+3$ vertices, an admissible projective transformation takes $P$ to a circumscribed polytope.
\end{theorem}

An admissible projective map preserves segments and supporting hyperplanes, hence the face lattice. Applying Theorem~\ref{thm:main} to one realization of each type proves Grünbaum's conjecture.

Steiner asked which three-dimensional polyhedra admit an inscribed realization in 1832 \cite[Question~77, p.~316]{steiner}. Rivin's characterization by dihedral angles and the algorithm of Hodgson, Rivin and Smith decide this question for each three-dimensional type \cite{rivin,hrs}. At most six facets give finitely many types to test. Theorem~\ref{thm:main} gives the affirmative answer for all of them directly. Padrol and Ziegler survey this history \cite[introduction and \S1]{pz}. In higher dimensions Gonska and Ziegler characterize inscribable stacked polytopes by the degrees in their dual trees \cite[Theorem~1]{gz}. Firsching used nonlinear optimization to find inscribed realizations of simplicial types \cite{firsching}.

Let $C_d(k)$ denote the convex hull of $k$ points on the moment curve $t\mapsto(t,t^2,\ldots,t^d)$. Chen and Padrol proved that, for $d\ge4$, $C_d(k)$ is not circumscribable once $k$ is sufficiently large \cite[Theorem~2]{cp}. Doolittle, Labbé, Lange, Sinn, Spreer and Ziegler found a quadric of signature $(1,4)$ through the fourteen facet normals of a realization of $C_4(7)$ and thereby proved it circumscribable \cite[Propositions~3.3--3.4 and Theorem~3.5]{dll}. Their search for such a quadric in dimension six was unsuccessful. They left the general $C_d(d+3)$ case open, observed that a counterexample would refute Grünbaum's conjecture, and suggested studying an alternating sequence of points on a line: “This question has an obvious line of attack: Gale duality” \cite[Questions~3.13 and~6.2 and the discussions following them]{dll}. We follow their quadric and Gale-diagram approach.

An earlier unreviewed post by himbodhisattva, whose authorship note credits GPT-5.6-sol as its primary writer, claims a circumscribed projective image of $C_d(d+3)$ for $t=0,\ldots,d+2$ in every $d\ge2$ \cite{blog}. After alternating the coordinate signs, its matrix combines the distances $|i-j|$ with a correction joining adjacent indices. Our construction extends this distance-form method to arbitrary positions and weights. There is a further consequence for simple polytopes, those with exactly $d$ facets incident to each vertex. Panina shows that every simple $d$-polytope with at most $d+3$ facets has the type of a face of the polar of some $C_D(D+3)$ \cite[Proposition~2.12 and proof of part~(2)]{panina}. Every positive-dimensional face of an inscribed polytope is inscribed in the sphere cut out by its affine hull. Thus the post's claim, together with Panina's result, would give an inscribed representative for every such simple type, or dually a circumscribed representative for each simplicial type with at most $d+3$ vertices. This implication leaves Grünbaum's conjecture open for nonsimple types. Theorem~\ref{thm:main} proves it for these types as well and treats every given realization.

The facet bound cannot be raised to $d+4$ in dimensions $d\ge3$. For $d\ge4$, the polar $C_d(d+4)^*$ is not inscribable \cite[Corollary~3.12]{dll}. In dimension three, Firsching used Rivin's criterion in Sage to check that the cube with one corner cut, which has seven facets, is not inscribable \cite{corner}. Every polygon type has a regular representative. For a specified polygon the five-facet bound is sharp. A projective image of a circle is a conic, and five vertices of a regular hexagon determine their conic. Moving the sixth vertex slightly off it preserves convexity and gives a hexagon with no projectively inscribed image.

\section{The main case: two relations among the facet slacks}\label{sec:maincase}
We first represent the polytope projectively by a section of a cone in the coordinates given by its facet inequalities. At most two linear relations are needed to define this cone. With two relations and no zero columns, the section consists of pairs of probability distributions with the same mean, and Lemma~\ref{lem:vertices} lists its vertices. Section~\ref{sec:distance} constructs a quadratic function that vanishes at those vertices and has negative definite quadratic part on the section's affine hull. Its zero set there is an ellipsoid, which an affine map takes to a sphere. Section~\ref{sec:end} treats the remaining cases and obtains the circumscribed statement by polarity.

Chen, Gouveia, Hare and Wiebe characterize inscribability by a positive semidefinite matrix of prescribed rank built from facet slacks \cite[Theorem~3]{cghw}. Here the small number of facets lets us construct an inscribing quadric explicitly.
Translate the origin into the interior and write $P=\{x:Ax\le b\}$ irredundantly, with $n$ inequalities and $b>0$. The entries of $b-Ax$ are the facet slacks at $x$. Boundedness gives $\{x:Ax\le0\}=\{0\}$. Thus a nonnegative vector $sb-Ax$ with $s\le0$ forces $x=0$ and $s=0$. Applying this to either sign of a kernel vector shows that $(s,x)\mapsto sb-Ax$ is injective. Its image is $\ker G$ for a matrix $G$ of rank $n-d-1\le2$, and the cone over $P$ is linearly isomorphic to $K=\ker G\cap\mathbb R^n_{\ge0}$. The columns of $G$ form a Gale transform of the homogeneous facet inequalities (see \cite[Lecture~6]{ziegler}). If a linear functional $f$ is positive on $K\setminus\{0\}$, dividing each nonzero vector $y\in K$ by $f(y)$ meets the section $f=1$ exactly once on its ray. The change from the original section $s=1$ to this one is an admissible projective map. The vector $b$ is strictly positive in $K$.

A zero column of $G$ contributes an independent orthant coordinate. Set these coordinates aside until Section~\ref{sec:end}. Suppose the reduced matrix has rank two, with rows $g_1,g_2$. Choose an integer $\lambda$ so that $\alpha=g_1+\lambda g_2$ has no zero entry. Each nonzero column rules out at most one $\lambda$. Put $\beta=g_2$ and $t_i=\beta_i/\alpha_i$. Multiply slack coordinate $i$ by $|\alpha_i|$, and call the resulting weights $p_i$ for $\alpha_i>0$ and $q_i$ for $\alpha_i<0$. Both signs occur since the reduced cone contains a strictly positive vector. In these coordinates the equations $Gy=0$ become equality of the masses and equality of the first moments. Define $m(p,q)=\sum_i p_i$ on the ambient space. On the linear span of the reduced cone this equals $\sum_j q_j$, and on the cone it is positive away from zero. Thus the section $m=1$ is
\[
 X=\{(p,q)\ge0:\ \textstyle\sum p_i=\sum q_j=1,\quad \sum t_i p_i=\sum t_j q_j\}.
\]
The three displayed equations define $\aff X$: normalizing the strictly positive point gives a relative neighborhood in their affine solution space contained in $X$.

\begin{lemma}\label{lem:vertices}
Each vertex of $X$ is either an opposite-sign pair at the same position or a two-point distribution and a singleton at its mean.
\end{lemma}
\begin{proof}
A point is a vertex precisely when the constraint columns on its positive support are independent. A dependence permits a small perturbation in both directions on that support. Conversely, in a convex decomposition both ends must vanish off the support, so independence forces them to coincide. The columns are $(1,0,t_i)$ and $(0,1,-t_j)$. At most three can be independent, and each sign must occur. For a pair the moments force equal positions. For a triple the two positions of the same sign must be distinct, say $a<b$. Positivity puts the singleton at $a<c<b$. Writing $L=c-a$, $R=b-c$, the endpoint weights (Figure~\ref{fig:vertex}) are $R/(L+R)$ and $L/(L+R)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.62cm]
\foreach \h/\name in {0/q,1/p}{
  \draw[gray] (-3.5,\h)--(2.5,\h);
  \node[left] at (-3.5,\h) {$\name$};}
\foreach \x/\h/\w in {-3/1/{2/5},2/1/{3/5},0/0/1}{
  \fill (\x,\h) circle (2pt) node[above] {$\w$};}
\foreach \x in {-3,0,2}{\node[below] at (\x,-.1) {$\x$};}
\end{tikzpicture}
\caption{A triple vertex. The distribution $p$ has weights $2/5$ and $3/5$ at positions $-3$ and $2$. The distribution $q$ is the singleton at their mean, zero.}\label{fig:vertex}
\end{figure}

\section{An ellipsoid through the vertices}\label{sec:distance}
We adapt the absolute-distance matrix in himbodhisattva's cyclic construction \cite{blog}. Its equally spaced indices are replaced by the real positions $t_i$, allowing any order of the two signs and coincident positions. Extend each distribution by zero off its coordinates. For any two weight vectors $\mu,\nu$ put
\[
 D(\mu,\nu)=\sum_{i,j}|t_i-t_j|\mu_i\nu_j,\qquad F(p,q)=D(p,p)+D(q,q)-D(p,q).
\]
At a shared position all distances vanish. In the triple of Lemma~\ref{lem:vertices} the endpoint distribution has self-distance $2LR/(L+R)$, exactly its mean distance to $c$. The singleton has self-distance zero. Hence $F$ vanishes at every vertex.

Let $s_1<\cdots<s_\ell$ be the distinct positions and let $h_k=s_{k+1}-s_k$ for $1\le k<\ell$. Write $U_k,V_k$ for the cumulative weights of $\mu,\nu$ through $s_k$. If $\sum_i\mu_i=\sum_i\nu_i=0$, the weights beyond this gap are $-U_k,-V_k$. Each distance counts each intervening gap once. Summing the two orders across each gap gives
\begin{equation}\label{eq:gap}
 D(\mu,\nu)=-2\sum_{k<\ell} h_k U_k V_k .
\end{equation}
This is the finite signed form of the one-dimensional energy-distance identity of Székely and Rizzo \cite[\S2, p.~1251, display before (2.3)]{energy}. We use the following bound only for directions $(\delta p,\delta q)$ in which each total mass is zero. Write $A_k,B_k$ for their respective cumulative weights through $s_k$. Since $2A_k B_k\le A_k^2+B_k^2$, \eqref{eq:gap} gives
\begin{equation}\label{eq:bound}
 F(\delta p,\delta q)=-2\sum h_k(A_k^2+B_k^2-A_kB_k)
 \le -\sum h_k(A_k^2+B_k^2).
\end{equation}

When positions coincide, moving weight between two coordinates of the same sign at the same site leaves all the cumulative weights unchanged. We supplement $F$ by a correction on those coordinates, in place of the adjacent-index correction in the cyclic construction \cite{blog}.
A bin $B$ consists of all coordinates of one sign at one site. With $x=(p,q)$ set $H(x)=\sum_B\sum_{i<j,\ i,j\in B}x_ix_j$. Lemma~\ref{lem:vertices} shows $H=0$ at every vertex. On a mass-zero direction $\xi=(\delta p,\delta q)$, if $a_B=\sum_{i\in B}\xi_i$, then
\[
 2H(\xi)=\sum_B a_B^2-\|\xi\|^2,\qquad
 \sum_B a_B^2\le4\sum_{k<\ell}(A_k^2+B_k^2).
\]
Indeed each bin sum is a successive difference of prefixes for its sign, with zero endpoints. Apply $(v-w)^2\le2v^2+2w^2$. Rank two gives at least two distinct sites. Put $h_*=\min h_k$ and choose $0<\epsilon<h_*/2$, for instance $\epsilon=h_*/4$. Set $\Phi_2=F+\epsilon H$. On mass-zero directions,
\[
 \Phi_2(\xi)
 \le -(h_*-2\epsilon)\sum_{k<\ell}(A_k^2+B_k^2)-\tfrac{\epsilon}{2}\|\xi\|^2.
\]
Thus $\Phi_2$ has negative definite quadratic part on $\aff X$. It vanishes at every vertex and, being strictly concave on $\aff X$, is positive at every other point of $X$. If $\dim X>0$, completing the square shows that $\{\Phi_2\ge0\}\cap\aff X$ is a solid ellipsoid of positive radius containing $X$, with every vertex on its boundary.

\section{Other ranks, zero columns and polarity}\label{sec:end}
In rank one multiply the nonzero coordinates by the absolute values of the row entries, and write $p,q$ for the resulting weights of either sign. On the cone their masses are equal. Again set $m(y)=\sum_i p_i$ for $y=(p,q)$. The section $X$ given by $m=1$ is a product of simplices. Its vertices have one unit coordinate of each sign. Hence $\Phi_1(y)=2m(y)^2-\|y\|^2$ vanishes at every vertex, and on directions with $m=0$ it equals $-\|y\|^2$. In rank zero the cone is an orthant and its simplex section has a circumsphere.

For rank one or two let $\Phi$ denote the corresponding homogeneous form $\Phi_1$ or $\Phi_2$. Suppose we restore $r>0$ zero columns, with coordinates $z=(z_1,\ldots,z_r)$. If the reduced section $X$ is a point, the whole cone is simplicial and we take a simplex section. Otherwise, let $W$ be the linear span of the reduced cone. The affine hull of $X$ is $W\cap\{m=1\}$, since $X$ contains a strictly positive point. On this affine space $\Phi$ has negative definite quadratic part, so completing the square gives a unique maximizer $y_c$. Its value $R=\Phi(y_c)$ is positive by strict concavity between any two vertices.

Put $S=\sum_i z_i$. In the section $m+S=1$ the old section and the new coordinate vertices form an iterated pyramid. Its defining functional is positive on the product cone away from zero. Consider the homogeneous form
\[
 \Psi(y,z)=\Phi(y)+R(2m(y)S+S^2-\textstyle\sum_i z_i^2).
\]
The product cone has the old extreme rays and the coordinate rays. The form vanishes on both. A direction parallel to this section has $y\in W$ and $m(y)+S=0$. Then $\eta=y+S y_c$ lies in $W\cap\ker m$, the direction space of $\aff X$. The derivative of $\Phi(y_c+t\eta)$ at $t=0$ is zero by maximality, so the bilinear form associated to $\Phi$ pairs $y_c$ and $\eta$ to zero. Substituting $y=-S y_c+\eta$ gives $\Psi(y,z)=\Phi(\eta)-R\sum_i z_i^2<0$ for every nonzero direction. Completing the square again gives an ellipsoid. Taking the ellipsoid to the unit ball by an affine map proves the first assertion.

For the second assertion translate $P$ so that $0$ lies in its interior, and let $P^\circ=\{y:x\cdot y\le1\text{ for all }x\in P\}$ be its polar. If $P$ has at most $d+3$ vertices, then $P^\circ$ has at most $d+3$ facets. Apply the first assertion to $P^\circ$. An interior point of its inscribed image lies inside the unit ball. A projective automorphism of the ball takes that point to the origin \cite[p.~285]{grunbaum}, \cite[Lemma~2]{cghw}. Indeed, rotate it to $(r,0,\ldots,0)$ and in homogeneous coordinates apply
\[
 (s,x_1)\longmapsto (s-rx_1,x_1-rs)/\sqrt{1-r^2}
\]
leaving the other coordinates fixed. This preserves $s^2-\|x\|^2$ and has positive denominator throughout the closed ball. Write $Q$ for the resulting inscribed polytope, with the origin in its interior. Its polar $Q^\circ$ contains the unit ball, and each inequality $v\cdot y\le1$ for a vertex $v$ of $Q$ is tangent at $v$.

To identify the projective map from $P$ to $Q^\circ$, let $C(T)$ denote the cone over $\{1\}\times T$, and put $J=\operatorname{diag}(1,-I_d)$. For a polytope $T$ with an interior origin,
\[
 C(T^\circ)=\{u:u^TJw\ge0\text{ for all }w\in C(T)\}.
\]
Indeed the inequalities at height one are precisely those of the polar, and an interior origin forces positive height on every nonzero dual ray. The maps above lift to an invertible matrix $M$ carrying $C(P^\circ)$ onto $C(Q)$. Dualizing in this pairing, $L=JM^{-T}J$ takes $C(P)$ onto $C(Q^\circ)$. For $x\in P$ write $L(1,x)=(s',y')$. Boundedness of $Q^\circ$ gives $s'>0$, so $x\mapsto y'/s'$ is an admissible projective map from $P$ onto the circumscribed polytope $Q^\circ$. This proves Theorem~\ref{thm:main}.

For rational facet data one can choose a rational interior point, row basis, chart, $\epsilon$ and center (solve the nonsingular linear critical-point equations). This yields a rational chart and rational ellipsoid. The final change to a round sphere can require square roots. Question~6.3 of \cite{dll} asks for rational coordinates on the round sphere for $C_4(7)^*$ and remains separate.

\section{Verification}
Lean proves \eqref{eq:gap} and \eqref{eq:bound} for arbitrary finite nondecreasing lists of real sites and two zero-mass weights, including ties. The geometric reductions, vertex classification, repeated-site correction, chart extension and polarity are proved in writing above. Exact rational computations test the construction on individual examples. One checker enumerates vertices from active facets for a six-dimensional example with nine facet inequalities, 23 vertices and coincident positions of the same sign. A second, independently written checker constructs and verifies certificates on 179 examples in dimensions two through eight, including 39 with repeated same-sign positions. Each certificate checks incidence with the quadric, chart positivity and definiteness on the chart kernel. In the \href{https://github.com/6/clank-lab/tree/few-facet-inscribability-v1/results/few-facet-inscribability}{versioned supplement}, the README gives the dependencies. Run \texttt{sh checks/verify.sh} from the supplement root and, in \texttt{lean/}, run \texttt{lake exe cache get} and \texttt{lake build}. The checking directories give the expected output hashes and the formal statements.

\end{document}